\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\hypersetup{pdftitle={Hurwitz stability of Turan determinants for the transformed polynomials of Mao and Xiao},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]

\numberwithin{equation}{section}

\newcommand{\C}{\mathbb C}

\newcommand{\proofto}[1]{\hfill\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}
\allowdisplaybreaks[1]

\newcommand{\HH}{\mathcal H}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}

\title[Hurwitz stability for the Mao--Xiao families]{Hurwitz stability of Tur\'an determinants for the transformed polynomials of Mao and Xiao}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men\dj u\v{s}i\'{c}}
\address{Independent researcher, Croatia}
\date{December 29, 2026}
\begin{document}
\begin{abstract}
Mao and Xiao asked whether the adjacent Tur\'an determinants of two transformed polynomial sequences are weakly Hurwitz stable. We give a computer-assisted proof of strict log-concavity in the index of the moduli of their polynomials on the closed right half-plane with the origin removed. Consequently every determinant with two positive gaps has a simple zero at zero and all its other zeros in the open left half-plane. We prove the boundary inequality by exact coefficient comparisons through index $799$. At higher indices we estimate consecutive quotients and their first differences, using a rational approximation on a bounded interval and a varying fixed point on the unbounded range. All finite tests use integer or rational arithmetic.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
For $d\in\{1,2\}$ let $F_{-1}=0$, $F_0=1$ and define $F_j=F_j^{(d)}(z)$ recursively for a complex variable $z$. With $w_j=(j+1)^d-j^d$, the recurrence is
\begin{equation}\label{rec}
 (j+1)^{d+1}(F_{j+1}-F_j)
 =j^{d+1}(F_j-F_{j-1})+w_j z F_j\qquad(j\ge0).
\end{equation}
In particular $F_1=1+z$ and $F_j(0)=1$ for $j\ge0$ by induction.
The coefficient multiplying $F_j$ in the formula for $(j+1)^{d+1}F_{j+1}$ is
\[
 \begin{cases}
 2j^2+2j+1+z & (d=1),\\
 (2j+1)(j^2+j+1+z) & (d=2).
 \end{cases}
\]
Thus these are respectively $\widetilde G_j$ and $\widetilde V_j$ in Mao and Xiao \cite[(4.1)--(4.2)]{MX}. Their original polynomials are $G_j(u)=\widetilde G_j(u^2+u)$ and $V_j(u)=\widetilde V_j(2u^2+2u)$. A real polynomial is Hurwitz stable if all its zeros have strictly negative real part, and weakly Hurwitz stable if all have nonpositive real part.

After Theorem~4.1 on p.~3177 of \cite{MX}, Mao and Xiao point out counterexamples for the original families and raise the question of weak stability for the adjacent determinants of the transformed families. We work in the transformed variable $z$. Put $\HH=\{z\in\C:\re z\ge0\}$. The polynomial indices and the gaps are integers.

\begin{introtheorem}\label{main}
Let $d=1$ or $2$. For every $n\ge1$ and every $z\in\HH\setminus\{0\}$,
\[
 |F_{n-1}(z)F_{n+1}(z)|<|F_n(z)|^2 .
\]
\proofto{endproof}
\end{introtheorem}

\begin{introcorollary}\label{gaps}
For either family, let $m\ge0$ and $h,k\ge1$. The polynomial
\[
 D_{m;h,k}(z)=F_{m+h}(z)F_{m+k}(z)-F_m(z)F_{m+h+k}(z)
\]
has a simple zero at $0$ and $D_{m;h,k}(z)/z$ is Hurwitz stable. In particular the question in \cite{MX} has an affirmative answer with $m=n-1$ and $h=k=1$.
\proofto{endproof}
\end{introcorollary}

The earlier nonvanishing criterion \cite[Theorem 24.1]{Prev} applies to $D_{n-1;1,1}(z)/z$ for real $d>0$ when $(n/(n+1))^d\le1/3$. The ratio $n/(n+1)$ increases from $1/2$. Hence at $d=1$ this gives no index, and at $d=2$ it gives $n=1$ only, since $(2/3)^2>1/3$. Our related work \cite{Signs} studies signs and counting profiles on the real line. Gao and Liu \cite{GL} treat generalized Tur\'an expressions using quotients. Here we prove the modulus bound for the two recurrences in \eqref{rec} and include the product argument giving arbitrary gaps.

\section{Proof strategy and dependencies}
We compare successive moduli on the positive imaginary axis. For $n<800$ we can square and compare coefficients. For $n\ge800$ there are two different approximations to the quotient. At small arguments its first correction is proportional to $1/n$. On a bounded intermediate interval a rational correction reduces the residual to order $n^{-4}$. For unbounded arguments we follow a fixed point that varies with the index. The first difference of consecutive quotients needs a separate estimate, since bounding each quotient alone can lose a factor of $n$.

\begin{center}
\begin{tikzpicture}[font=\small,>=Stealth,
 box/.style={draw,rounded corners=2pt,align=center,inner sep=4pt,text width=31mm},
 main/.style={box,very thick,fill=black!7},
 ext/.style={box,draw=citeblue,dashed,text=citeblue},
 pathline/.style={->,semithick}]
 \node[ext] (ext) at (0,0) {Mao--Xiao \cite{MX}\\Question, p.~3177};
 \node[box] (bd) at (4.2,0) {Lemma \ref{boundary}\\Boundary test};
 \node[box] (co) at (0,-1.7) {Lemma \ref{finite}\\Initial indices};
 \node[box] (in) at (4.2,-1.7) {Lemma \ref{basic}\\Quotient error};
 \node[box] (fp) at (8.4,-1.7) {Lemma \ref{fixed}\\Fixed point};
 \node[box] (sm) at (2.1,-3.4) {Lemma \ref{small}\\Small arguments};
 \node[box] (md) at (6.3,-3.4) {Lemma \ref{mid}\\Rational estimate};
 \node[box] (track) at (10.5,-3.4) {Lemma \ref{track}\\Quotient tracking};
 \node[box] (diff) at (10.5,-5.2) {Lemma \ref{diff}\\First differences};
 \node[main] (A) at (4.2,-5.2) {Theorem \ref{main}\\Strict inequality};
 \node[main] (B) at (4.2,-6.9) {Corollary \ref{gaps}\\Two gaps};
 \draw[->,dashed,citeblue] (ext)--(bd);
 \foreach \up/\dn in {bd/co,bd/in,bd/fp,in/sm,in/md,fp/track,track/diff,sm/A,md/A,diff/A,A/B}
   \draw[pathline] (\up)--(\dn);
 \draw[pathline] (co.south) |- ([yshift=4pt]A.west);
\end{tikzpicture}

\small Solid arrows show the direction of proof. Shaded boxes give the main results. The dashed arrow identifies the question. The finite calculations are detailed in the respective lemmas.
\end{center}

\section{Reduction to a boundary inequality}
For $j\ge0$ put
\[
 b_j=\left(\frac j{j+1}\right)^d,\qquad
 \lambda_j=\left(\frac j{j+1}\right)^{d+1},\qquad
 \kappa_j=\frac{1-b_j}{j+1}=\frac{d}{(j+1)^2}-\frac{d-1}{(j+1)^3}.
\]
For $u\ne-1$ set $\phi(u)=u/(1+u)$. For $j\ge1$ define, wherever the denominators are nonzero,
\[
 q_j=\frac{F_j}{F_{j-1}}-1,\qquad U_j=q_j-q_{j+1},\qquad B_j=\frac{U_j}{1+q_j}.
\]

\begin{lemma}\label{boundary}
All $F_j$ with $j\ge0$ are nonvanishing in $\HH$. There $q_1=z$ and
\begin{equation}\label{ric}
 q_{j+1}=\kappa_j z+\lambda_j\phi(q_j)\qquad (j\ge1).
\end{equation}
For any fixed $n\ge1$ it suffices for Theorem~\ref{main} to prove
\begin{equation}\label{test}
 2\re B_n>|B_n|^2\qquad(z=iy,\ y>0).
\end{equation}
\end{lemma}
\begin{proof}
Suppose first that $\re z,\im z\ge0$. Division of \eqref{rec} by $(j+1)^{d+1}F_j$ gives \eqref{ric} since $1-F_{j-1}/F_j=\phi(q_j)$. For $u$ in the closed first quadrant,
\[
 \phi(u)=\frac{u+|u|^2}{|1+u|^2},\quad |1+u|\ge\max(1,|u|),\quad
 |\phi(u)|\le\min(1,|u|).
\]
Starting with $F_0=1$ and $q_1=z$, we get $q_j$ in this quadrant and $F_j=F_{j-1}(1+q_j)\ne0$ at every step. Complex conjugation gives the other quadrant.

By \eqref{rec}, $F_j$ has degree $j$ and its leading coefficient for $j\ge1$ is $\kappa_{j-1}$ times that of $F_{j-1}$. Hence
\[
 \frac{F_{n-1}F_{n+1}}{F_n^2}
 =\frac{1+q_{n+1}}{1+q_n}=1-B_n
 \longrightarrow\frac{\kappa_n}{\kappa_{n-1}}<1\qquad(|z|\longrightarrow\infty).
\]
Indeed $1-b_j$ is positive and strictly decreasing. Condition \eqref{test} is $|1-B_n|^2<1$ after expansion. It gives the bound on both open imaginary rays by conjugation. The quotient has value $1$ at zero and modulus strictly less than $1$ on every sufficiently large semicircle in $\HH$. Apply the maximum-modulus principle on the enclosed half-disc. The quotient is nonconstant by its limit at infinity, so the bound is strict in the interior. Increasing the radius gives the claim.
\end{proof}

\subsection*{Notation for the three analytic ranges}
Throughout the boundary calculation $z=iy$, $y>0$. Use the square root with positive real part and write
\[
 \beta=\frac{\sqrt{d^2+4dz}-d}{2},\quad x=\re\beta,\quad
 t=|\beta|,\quad K_n=n(n+1)B_n.
\]
Since $(\re\sqrt{d^2+4dz})^2=(|d^2+4dz|+d^2)/2>d^2$, we have $x>0$. From $dz=\beta(d+\beta)$ it follows that $t^2\le d|z|$, and taking real parts gives
\begin{equation}\label{beta}
 t^2=2x^2+dx,\quad
 \frac{x}{t}=\frac{2t}{d+\sqrt{d^2+8t^2}},\quad
 x\ge\begin{cases}t^2/(2d)&(t\le d),\\t/2&(t\ge d).\end{cases}
\end{equation}
For the two inequalities, bound the denominator by $4d$ or $4t$, respectively. In terms of $K_n$, the test is
\begin{equation}\label{Ktest}
 2\re K_n>\frac{|K_n|^2}{n(n+1)}.
\end{equation}
The table records the coverage. Decimal constants used in inequalities below are exact rationals.
\begin{center}\small
\begin{tabular}{lll}\toprule
Index & Range & Test\\\midrule
$1\le n<800$ & all $t>0$ & Lemma~\ref{finite}\\
$n\ge800$ & $t\le3$ or $t^2\le n/100$ & Lemma~\ref{small}\\
$n\ge800$ & $3\le t\le130$ & Lemma~\ref{mid}\\
$n\ge800$ & $t\ge130$, $t^2>n/100$ & Lemma~\ref{diff}\\\bottomrule
\end{tabular}
\end{center}

\section{The finite coefficient test}
For $Y=y^2$ put $J_j(Y)=F_j(iy)F_j(-iy)$. This is a polynomial in $Y$ because the product is even in $y$. Write $[Y^r]$ for coefficient extraction.

\begin{lemma}\label{finite}
For $1\le n\le799$ and $1\le r\le2n$ we have
\[
 [Y^r]\big(J_n^2-J_{n-1}J_{n+1}\big)>0.
\]
Consequently \eqref{test} holds for these indices.
\end{lemma}
\begin{proof}
We give the finite calculation in integer form. Write $F_j=P_j/a_j$ with $P_j$ a primitive integer polynomial and $a_j=P_j(0)>0$ for $j\ge0$. Start with $P_{-1}=0$, $P_0=1$, $a_{-1}=a_0=1$. For $j=0,\ldots,799$, set $s=d+1$, $L=\operatorname{lcm}(a_j,a_{j-1})$ and form
\[
 C=\big((j+1)^s+j^s+w_j z\big)\frac L{a_j}P_j
       -j^s\frac L{a_{j-1}}P_{j-1}.
\]
Then $C(0)=(j+1)^s L$. Divide $C$ and $C(0)$ by the positive gcd of the coefficients of $C$ to get $P_{j+1}$ and $a_{j+1}$. This is precisely \eqref{rec}. To compute $A_j=a_j^2J_j$, split $P_j(z)=E_j(z^2)+z O_j(z^2)$. Multiplication at $z=\pm iy$ gives
\[
 A_j(Y)=E_j(-Y)^2+Y O_j(-Y)^2.
\]
Thus degree $r$ equals $(-1)^r$ times the difference of coefficient $r$ of $E_j^2$ and coefficient $r-1$ of $O_j^2$, with missing coefficients zero.

Here is the comparison loop, with $A_0=1$. In each row calculate $A_{n+1}$ before comparing, retaining $A_{n-1}$ and $A_n$. For $n=1,\ldots,799$, put $p=a_{n-1}a_{n+1}$, $q=a_n^2$, $g=\gcd(p,q)$. For $r=0,\ldots,2n$ form
\[
 c_r=(p/g)^2\sum_{a=0}^r [Y^a]A_n\,[Y^{r-a}]A_n
    -(q/g)^2\sum_{a=0}^r [Y^a]A_{n-1}\,[Y^{r-a}]A_{n+1}.
\]
These are the desired coefficients times $(pq/g)^2$. The exact calculation in \texttt{initial.cpp} gives
\begin{center}
\begin{tabular}{rrrr}\toprule
$d$ & $c_0=0$ & $c_r>0$, $r\ge1$ & failed comparisons\\\midrule
$1$ & $799$ & $639\,200$ & $0$\\
$2$ & $799$ & $639\,200$ & $0$\\\bottomrule
\end{tabular}
\end{center}

For detail on the multiplication, nonnegative vectors are packed into one integer each in radix $2^B$. The program checks nonnegativity at packing. If the input coefficient bit lengths are at most $b_1,b_2$ and the shorter length is $l$, choose $B$ by rounding $b_1+b_2+\lfloor\log_2 l\rfloor+1$ up to a multiple of eight. Each convolution coefficient is less than $l\,2^{b_1+b_2}<2^B$. Unpacking the product therefore returns the exact convolution. All signed subtractions take place outside the packed product.

Since $J_j(0)=1$, the constant term vanishes also by inspection. At $Y>0$ the polynomial difference is positive. As $J_j=|F_j(iy)|^2$, taking square roots gives the strict modulus bound and hence \eqref{test}.
\end{proof}

\section{Small arguments}
\label{inner}
We now work with $n\ge800$. For $j\ge1$ put $g_j=jq_j$, $e_j=g_j-\beta$ and $A_0=t^2(t+(d-1)/2)$. By \eqref{ric},
\begin{equation}\label{g}
 g_{j+1}=\Psi_j(g_j),\qquad
 \Psi_j(u)=(1-b_j)z+\frac{b_j u}{1+u/j}.
\end{equation}
Indeed $(j+1)\lambda_j=jb_j$ and $(j+1)\kappa_j=1-b_j$.

\begin{lemma}\label{basic}
For every $j\ge1$,
\begin{align}
 |e_j|&\le j^{-d}\left(\frac{t^2}d+A_0\sum_{i=1}^{j-1}i^{d-2}\right),\label{e1}\\
 |e_j|&\le 2t^2/j\qquad(t\ge d).\label{e2}
\end{align}
For all $t>0$ we also have
\begin{equation}\label{Kerr}
 |K_n-\beta|
 \le(1+d+2t+|e_n|)|e_n|+\frac{A_0}n+\frac{t(t+|e_n|)}n .
\end{equation}
\end{lemma}
\begin{proof}
The exact difference formula for \eqref{g} is
\[
 \Psi_j(u)-\Psi_j(v)=\frac{b_j(u-v)}{(1+u/j)(1+v/j)} .
\]
Using $z-\beta=\beta^2/d$ and $((1+1/j)^d-1)/d=1/j+(d-1)/(2j^2)$ gives
\begin{align*}
 R_j:=\Psi_j(\beta)-\beta
 &=(1-b_j)\beta^2/d-b_j\beta^2/(j+\beta)\\
 &=b_j\beta^2\left(\frac{\beta}{j(j+\beta)}+\frac{d-1}{2j^2}\right).
\end{align*}
Consequently $e_{j+1}=L_j e_j+R_j$ with $L_j=b_j/((1+g_j/j)(1+\beta/j))$. Both factors in the denominator have modulus at least one. Thus $|L_j|\le b_j$ and $|R_j|\le b_j A_0/j^2$. Multiply the inequality for $|e_{j+1}|$ by $(j+1)^d$ and sum, starting with $e_1=z-\beta=\beta^2/d$. This proves \eqref{e1}.

For $t\ge d$ use $|j+\beta|\ge j+x$ and $x\ge t/2$. The estimate \eqref{e2} holds at $j=1$. If it holds at $j$, then
\[
 \frac{|e_{j+1}|}{t^2}
 \le b_j\left(\frac{2+t/j}{j+x}+\frac{d-1}{2j^2}\right)
 \le b_j\left(\frac2j+\frac{d-1}{2j^2}\right)
 \le\frac2{j+1}.
\]
The final inequality is equality for $d=1$, while for $d=2$ it reduces to $2j+1/2\le2j+2$.

For the first difference, $n(n+1)U_n=(n+1)g_n-ng_{n+1}$. Thus
\[
 n(n+1)U_n-\beta=\big(1+n(1-L_n)\big)e_n-nR_n.
\]
If $|a|,|b|,|c|\le1$, then $|1-abc|\le |1-a|+|1-b|+|1-c|$ by telescoping. Apply this to $b_n$ and the two reciprocal factors in $L_n$. We have $n(1-b_n)\le d$ by $1-s^d\le d(1-s)$ for $0\le s\le1$. For $\re u\ge0$, $n|1-(1+u/n)^{-1}|\le |u|$. We obtain
\[
 n|1-L_n|\le d+|g_n|+t\le d+2t+|e_n|.
\]
Finally $K_n-\beta=(n(n+1)U_n-\beta-\beta q_n)/(1+q_n)$. Use $|1+q_n|\ge1$ and $|q_n|\le(t+|e_n|)/n$ to get \eqref{Kerr}.
\end{proof}

\begin{lemma}\label{small}
For $n\ge800$, \eqref{Ktest} holds if $t\le3$ or $t^2\le n/100$.
\end{lemma}
\begin{proof}
First suppose $0<t\le d$. For $d=1$ we have $\sum_{i<n}1/i\le1+\log n$ by integral comparison. Thus \eqref{e1} gives $|e_n|/t^2\le(2+\log n)/n<0.011$. The latter function decreases for $n\ge800$, and $\log 800<6.8$ follows by summing the terms through degree $12$ of $\exp(6.8)$. For $d=2$ the sum in \eqref{e1} is $n-1$, so $|e_n|/t^2\le2.5/n<0.0032$. Put $a=0.011$ or $0.0032$, respectively. Dividing \eqref{Kerr} by $t^2$ gives the bound
\[
 (1+3d+ad^2)a+\frac{d+(d-1)/2+1+ad}{800}<0.05
\]
in both cases. Hence $\re K_n>(1/(2d)-0.05)t^2\ge0.2t^2$ and $|K_n|\le1.1t$, proving \eqref{Ktest}.

Suppose now $t\ge d$. Substitute \eqref{e2} into \eqref{Kerr} to obtain
\begin{align*}
 \frac{|K_n-\beta|}{t}
 &\le \frac{(2+2d+(d-1)/2)t+5t^2+4t^3/n}{n}
      +\frac{t+2t^2/n}{n}\\
 &\le (9+4t/n)\frac{t^2}n+\frac{t+2t^2/n}n .
\end{align*}
Here $2+2d+(d-1)/2\le4t$. For $t\le3$ put $t=3$, $n=800$ in the last expression to get a bound below $0.106$. For $t^2\le n/100$ use $t^2/n\le0.01$ and $t/n\le1/(10\sqrt n)<0.0036$ to get the same bound. By \eqref{beta}, $\re K_n>0.394t$ and $|K_n|<1.106t$. In both ranges $t/n<0.004$, so $1.106^2t/(n(n+1))<0.788$. This proves \eqref{Ktest}.
\end{proof}

\section{The intermediate interval}
\begin{lemma}\label{mid}
For $n\ge800$ and $3\le t\le130$, inequality \eqref{Ktest} holds.
\end{lemma}
\begin{proof}
\emph{Step 1. The rational comparison.}
Define
\[
 A=\begin{cases}
 -\beta^2/(4\beta-2)&(d=1),\\
 -\beta/4&(d=2),
 \end{cases}
 \qquad Y_j=\beta+\frac{\beta^2}{2(j+A)},\quad f_j=g_j-Y_j .
\]
We use $Y_j$ only for $j\ge j_0=\lceil n/2\rceil$. For $T\in\{3,\ldots,129\}$ take $T\le t\le b=T+1$ and set
\[
 N=800,\quad u=2b/N,\quad w=b/N,\quad
 a=(4-2/T)^{-1},\qquad F=1-au .
\]
Since $|4\beta-2|\ge4t-2$, we have $|A|\le at$ in both cases. Also $a\le0.3$ and $t/j\le u\le0.325$. Hence $|j+A|\ge Fj>0$.
For a rational lower bound on $x/t$, put
\[
 X=\frac{2T\cdot10^6}{2\cdot10^6+1+\lfloor\sqrt{(4+8T^2)10^{12}}\rfloor}.
\]
In \eqref{beta}, divide the denominator and numerator by $t$. The result decreases with $d/t$, which is at most $2/T$. Rounding the square root upward as displayed thus gives $x/t\ge X$.
Set
\[
 c_1=X-\frac u{2F},\qquad c_2=\max(0,X-2u),\qquad
 L=\frac{c_1+c_2}{(1+c_1u)(1+c_2u)}.
\]
We have $\re Y_j\ge x-t^2/(2Fj)\ge c_1t$ and $\re g_j\ge c_2t$ by the first quadrant and \eqref{e2}. The rational checks below give $c_1>0$, $LT>3$ and $Lu<1$ on each interval. In particular $j+Y_j\ne0$.

\emph{Step 2. The residual.}
Let $r_j=Y_{j+1}-\Psi_j(Y_j)$, $p=j+A$ and $Z=2\beta p+\beta^2$, so $Y_j=Z/(2p)$. Multiply $r_j$ by $(j+1)^d(j+1+A)(j+A)(j+Y_j)$ and call the product $N_j$. Direct substitution in \eqref{g} gives
\begin{align*}
 4N_j={}&\big[(j+1)^d(Z+2\beta)-2((j+1)^d-j^d)z(p+1)\big](2jp+Z)\\
 &-2j^{d+1}Z(p+1).
\end{align*}
Using $z=\beta+\beta^2/d$ and the indicated $A$, the expansion in powers of $j$ is
\[
\begin{array}{c|ccc}
 d &[j^0]N_j &[j^1]N_j &[j^k]N_j,\ k\ge2\\\hline
 1 &\beta^4(\beta-1)^3/(4\beta-2)^2 &0&0\\
 2 &\beta^5/32 &\beta^4(2\beta-1)/32 &0 .
\end{array}
\]
In particular $r_j$ is this polynomial divided by the product defining $N_j$. Since $x\ge t/2$, we have $|\beta-1|^2=t^2+1-2x\le t^2$. For $d=1$ the numerator is bounded by $a^2t^5$. For $d=2$ use $|2\beta j+\beta-j|\le tj(2+2/N+1/T)$. The denominator is at least $F^2 j^{d+3}$. Consequently
\begin{equation}\label{res}
 |r_j|\le R t^5/j^4,\qquad
 R=F^{-2}\max\{a^2,(2+1/T+2/N)/32\}.
\end{equation}

\emph{Step 3. Propagation.}
Subtraction gives $f_{j+1}=L'_j f_j-r_j$ where
\[
 L'_j=\frac{b_j}{(1+g_j/j)(1+Y_j/j)}.
\]
Writing $\sigma=t/j$, we have
\[
 1-|L'_j|\ge
 \frac{(c_1+c_2)\sigma+c_1c_2\sigma^2}
      {(1+c_1\sigma)(1+c_2\sigma)}\ge L\sigma .
\]
Thus $|f_{j+1}|\le(1-Lt/j)|f_j|+Rt^5/j^4$ with nonnegative multiplier. Put $C=R/(L-3/T)$. An upper bound on the accumulated contribution of the residuals starting at zero at $j_0$ is $Ct^4/j^3$. Indeed
\[
 (1-Lt/j)\frac{Ct^4}{j^3}+\frac{Rt^5}{j^4}
 =\frac{Ct^4}{j^3}\left(1-\frac{3t}{Tj}\right)
 \le\frac{Ct^4}{j^3}(1-3/j)\le\frac{Ct^4}{(j+1)^3},
\]
where the last step uses convexity of $(1+s)^{-3}$ for $s\ge0$. For the initial error, \eqref{e2} gives $|f_{j_0}|\le (2+1/(2F))t^2/j_0$. The product of multipliers is bounded by
\[
 \exp\left(-Lt\sum_{j=j_0}^{n-1}1/j\right)
 \le(j_0/n)^{Lt}\le(1/2+1/N)^{\lfloor LT\rfloor},
\]
using $\sum_{j=j_0}^{n-1}1/j\ge\int_{j_0}^n ds/s$. Combining these bounds yields
\begin{equation}\label{fend}
 \frac{|f_n|}t\le E=Cw^3+Dw,\qquad
 D=2\left(2+\frac1{2F}\right)(1/2+1/N)^{\lfloor LT\rfloor}.
\end{equation}

\emph{Step 4. Recovering the difference.}
The exact equality
\[
 n(n+1)U_n=(n+1)Y_n-nY_{n+1}
        +\big(1+n(1-L'_n)\big)f_n+nr_n
\]
avoids multiplying the bound for $f_n$ by $n$. As in Lemma~\ref{basic}, $n|1-L'_n|\le d+|g_n|+|Y_n|$. Use $|g_n|\le t+2t^2/n$, $|Y_n|\le t+t^2/(2Fn)$ and $n|r_n|/t\le Rbw^3$. By \eqref{fend}, the last two terms together have modulus at most $tE'$ with
\[
 E'=\left(3+2b+\left(2+\frac1{2F}\right)bw\right)E+Rbw^3 .
\]
For the remaining terms,
\[
 (n+1)Y_n-nY_{n+1}-\beta
 =\frac{\beta^2}2\,\frac{2n+1+A}{(n+A)(n+1+A)}.
\]
Here $|n+A|$ and $|n+1+A|$ are at least $n(1-aw)$. Also $|q_n|\le(|Y_n|+|f_n|)/n\le w(1+w/(2(1-aw))+E)$. As in \eqref{Kerr} division by $1+q_n$ incurs an additional error of at most $t|q_n|$. We conclude that
\[
 \frac{|K_n-\beta|}t\le P=E'
 +\frac{w(2+1/N+aw)}{2(1-aw)^2}
 +w\left(1+\frac{w}{2(1-aw)}+E\right).
\]

\emph{Step 5. Finite rational calculation.}
For each integer $T=3,\ldots,129$, compute $X$ by integer square root, followed in order by $F,c_1,c_2,L,R,C,D,E,E',P$ above. Integer division of the numerator of $LT$ by its denominator gives the exponent in $D$. The loop \texttt{pades} in \texttt{bounds.py} checks $F>0$, $c_1>0$, $LT>3$ and $Lu<1$ in all $127$ rows. The minimum occurs at $T=129$ and the resulting bound in every interval is
\[
 2(X-P)-(1+P)^2\frac b{N(N+1)}>0.171 .
\]
Since $\re K_n\ge(X-P)t$ and $|K_n|\le(1+P)t$, positivity of this expression gives \eqref{Ktest}.
\end{proof}

\section{Large arguments and a varying fixed point}
Assume in this and the next section that
\begin{equation}\label{large}
 n\ge800,\qquad t\ge130,\qquad t^2>n/100.
\end{equation}
The parameter $t/n$ need not be bounded. We first obtain an estimate for $q_j$ using the natural scale of a fixed point, then estimate $U_j$ on the smaller scale of its first difference.

\subsection{Geometry of the fixed point}
For real $j>0$ put $\xi_j=dz/j^2$. This notation also allows us to differentiate our comparison quantities. The actual quotients $q_j$ are used at integer indices only.

\begin{lemma}\label{fixed}
There is a unique solution $Q_j$ in the closed first quadrant to $Q_j=\xi_j+\phi(Q_j)$. Set $v_j=|Q_j|$ and, for $s>0$, define
\[
 c(s)=\frac{\sqrt{s^2+8}-s}{4},\quad
 R(s)=\sqrt{1+s^2+2s c(s)},\quad H(s)=s/R(s).
\]
Then $R$ and $H$ increase, $|1+Q_j|=R(v_j)$, and
\begin{align}
 R(s)&\ge1+s/\sqrt2,\qquad H(s)\le\min(1,s/(1+0.707s)),\label{R}\\
 \frac{|\xi_j|}{v_j}&=H(v_j),\qquad
 \re\left(\frac{Q_j}{2+Q_j}\right)\ge\frac1{\sqrt2}\left|\frac{Q_j}{2+Q_j}\right|.\label{angle}
\end{align}
Furthermore, for $0<j\le k$,
\begin{equation}\label{growth}
 v_k\le v_j\le(k/j)^2v_k,\qquad |Q_{j+1}-Q_j|\le2v_j/j.
\end{equation}
Writing $v=v_n$, $\mu=\min(v,1)$ and $w=n\mu$, we have $w\ge130$ and $n\le100w^2$.
\end{lemma}
\begin{proof}
The map $u\mapsto\xi_j+\phi(u)$ takes the closed set of first-quadrant points with $|u|\ge|\xi_j|$ into itself because $\xi_j$ is positive imaginary and $\im\phi(u)\ge0$. Since
\[
 \phi(u)-\phi(a)=\frac{u-a}{(1+u)(1+a)},\qquad
 |1+u|^2\ge1+|\xi_j|^2
\]
on this set, its contraction constant is at most $(1+|\xi_j|^2)^{-1}<1$. The fixed point theorem applies in this complete set, and any first-quadrant solution belongs to it.

Multiplication by $1+Q_j$ gives $Q_j^2=\xi_j(1+Q_j)$. Write $s=v_j$, $c=\re Q_j/s$. Taking real parts of $Q_j^2(1+\overline{Q_j})=\xi_j|1+Q_j|^2$ gives $s^2(2c^2-1)+s^3 c=0$, so $c=c(s)$. Thus
\[
 |1+Q_j|^2=1+s^2+2sc
 =1+s^2/2+s\sqrt{s^2+8}/2\ge(1+s/\sqrt2)^2 .
\]
This formula gives monotonicity of $R$. Since $c(s)=2/(\sqrt{s^2+8}+s)$ decreases, $R(s)^2/s^2=1+s^{-2}+2c(s)/s$ decreases, proving monotonicity of $H$. The equation for $Q_j^2$ gives $|\xi_j|/s=s/R(s)$. The real part of $Q_j/(2+Q_j)$ divided by its modulus is $(s+2c)/\sqrt{s^2+4sc+4}$. The identity
\[
 2(s+2c)^2-(s^2+4sc+4)=s^2+4(sc+2c^2-1)=s^2
\]
proves the angle estimate.

The solution has positive imaginary and real parts by the defining map. The derivative of $Q^2-\xi_j(1+Q)$ in $Q$ at $Q_j$ is $Q_j(2+Q_j)/(1+Q_j)\ne0$. Local differentiability therefore follows from the implicit function theorem. Differentiation, using $j\xi_j'=-2\xi_j$, gives
\[
 \frac{jQ'_j}{Q_j}=-\frac{2(1+Q_j)}{2+Q_j}.
\]
The right side has modulus at most two and negative real part, since $|1+Q_j|\le|2+Q_j|$ and $\re((1+Q_j)(2+\overline{Q_j}))>0$. Integrate $-2\le j(\log v_j)'\le0$ from $j$ to $k$ and $|Q'_s|\le2v_s/s$ from $j$ to $j+1$ to get \eqref{growth}. Finally $v^2=|\xi_n|R(v)\ge d|z|/n^2\ge t^2/n^2$. For $v<1$, $w=nv\ge t$ and \eqref{large} gives $n<100w^2$. For $v\ge1$ we have $w=n\ge800$.
\end{proof}

\subsection{Constants and index ranges}
The constants in the next two sections are local to the large-argument analysis. For the two stages of the comparison set
\[
 \begin{gathered}
 j_0=\lceil n/2\rceil,\qquad j_1=\lceil0.72n\rceil,\qquad
 J=0.72n-2,\quad j_*=0.717,\\
 r_0=(1+2/n)^3,\qquad r_1=(1+1/J)^5,\qquad r=1.009 .
 \end{gathered}
\]
Since $n\ge800$, $J\ge j_* n$ and
\begin{equation}\label{rbound}
 r_0\le1+6.02/n,\qquad r_1\le1+7.1/n\le r .
\end{equation}
Indeed $n((1+c/n)^a-1)$ decreases with $n$ for $c>0$ and positive integer $a$ by binomial expansion. Take $n=800$ with $(c,a)=(2,3)$ and $(1/j_*,5)$. Also $j_1-1-j_0\ge0.22n-2\ge0.21n$ and $n-j_1\ge0.28n-1\ge0.27n$.

Choose a row of the following table with $\ell\le\mu\le u$. The last row includes arbitrarily large $v$. By Lemma~\ref{fixed}, $w\ge w_0=\max(130,800\ell)$.
\begin{equation}\label{rows}
\begin{array}{ccrrrrr}\toprule
 \ell&u&w_0&A&L&L'&k_0\\\midrule
 0&0.2&130&0.575&11.1&11.6&1.935\\
 0.2&0.4&160&0.52&13&14&1.52\\
 0.4&1&320&0.4&20.2&22.4&1.251\\\bottomrule
\end{array}
\end{equation}
In this and the next section, all estimates involving $\exp(-s)$ at a fixed positive $s$ are verified with the rational upper bound
\begin{equation}\label{taylor}
 \mathcal E(s)=\left(\sum_{i=0}^{60}s^i/i!\right)^{-1}\ge\exp(-s).
\end{equation}
All omitted terms in the exponential series of $s$ are positive.

\subsection{Tracking the quotient}
\begin{lemma}\label{track}
For each row of \eqref{rows}, and all $j_1\le j\le n$,
\begin{align}
 \frac{j|q_j-Q_j|}{v_j}&\le L/\mu,\qquad
 \frac{j|q_{j-1}-Q_j|}{v_j}\le L'/\mu,\label{trackres}\\
 H(v_j)&\le k_0\mu.\label{kbound}
\end{align}
The first inequality in \eqref{trackres} holds also at $j=j_1-1$.
\end{lemma}
\begin{proof}
Put $a=0.707$, so $a<1/\sqrt2$, and $\alpha=r_0/R(v)$. By \eqref{R} and \eqref{rbound},
\begin{equation}\label{alpha}
 1-\alpha\ge
 1-\frac{1+6.02/n}{1+a\mu}
 \ge\mu\frac{a-6.02/w_0}{1+au}>A\mu.
\end{equation}
The strict inequality follows by substitution from the table. For $j\ge j_1$ and $j\le n$, \eqref{growth} gives $v_j\le v/0.719^2$. If $v<1$, then
\[
 H(v_j)\le H(v/0.719^2)
 \le\frac{\mu}{0.719^2+a\mu}
 \le\frac{\mu}{0.719^2+a\ell}\le k_0\mu .
\]
For $v\ge1$ use $H\le1\le k_0\mu$. This proves \eqref{kbound}.

For $j_0\le j<n$ the coefficients satisfy
\[
 |\kappa_j z-\xi_j|\le3|\xi_j|/j,\qquad
 1-\lambda_j\le3/j .
\]
Indeed $\kappa_j z/\xi_j=(j/(j+1))^2(1-(d-1)/(d(j+1)))$ lies between $(j/(j+1))^3$ and $1$, as does $\lambda_j$. Use $1-s^3\le3(1-s)$ for $0\le s\le1$.
Subtracting the fixed point equation from \eqref{ric}, and then shifting the index of the fixed point, gives
\begin{align*}
 q_{j+1}-Q_{j+1}={}&\lambda_j\frac{q_j-Q_j}{(1+q_j)(1+Q_j)}
 +(\kappa_j z-\xi_j)\\
 &+(\lambda_j-1)\phi(Q_j)+(Q_j-Q_{j+1}).
\end{align*}
Define $P_j=j|q_j-Q_j|/v_j$. The change of scale is at most
\[
 \frac{(j+1)v_j}{jv_{j+1}}\le(1+1/j)^3\le r_0.
\]
Since $v\le v_j\le4v$ in this range, the preceding estimates yield
\begin{align}
 P_{j+1}
 &\le\alpha P_j+r_0\big(3H(4v)+3/R(v)+2\big)\nonumber\\
 &\le\alpha P_j+r_0 F,\label{iterate}\\[-2pt]
 F&=\begin{cases}
 12u/(1+4au)+3/(1+au)+2 &(u\le0.4),\\
 8 &(u=1).
 \end{cases}\nonumber
\end{align}
For the first bound use $|\xi_j|/v_j=H(v_j)$, $|\phi(Q_j)|/v_j=1/R(v_j)$ and \eqref{growth}. For the second, if $u\le0.4$, then $v=\mu\le u$ and the derivative of $12s/(1+4as)+3/(1+as)+2$ is
\[
 12/(1+4as)^2-3a/(1+as)^2
 \ge12/(1+1.6a)^2-3a>0\quad(0\le s\le0.4).
\]
For $u=1$ apply $H\le1$ and $R\ge1$.

At $j_0$ we have $|q_{j_0}|\le |\xi_{j_0}|+1$ because $0<\kappa_{j_0-1}\le d/j_0^2$ and $|\phi(q_{j_0-1})|\le1$. Since $|\xi_{j_0}|\le v_{j_0}$, this gives
\[
 P_{j_0}\le (2+1/v)(n/2+1).
\]
After at least $0.21n$ steps, iterating \eqref{iterate} and using \eqref{alpha} gives
\[
 P_j\le\frac{r_0F}{A\mu}+
 (2+1/v)(n/2+1)\exp(-0.21Aw)
 \qquad(j_1-1\le j\le n).
\]
Multiply by $\mu$ and use $\mu/v\le1$, $n/2+1\le0.502n$ and $n\le100w^2$. The function $s^2\exp(-bs)$ decreases for $bs>2$ by differentiation. Here $0.21Aw_0>2$ in every row. Consequently
\begin{equation}\label{Ltest}
 \mu P_j\le (1+6.02/800)F/A+
 0.502(2u+1)100w_0^2\mathcal E(0.21Aw_0)<L .
\end{equation}
For the shifted estimate, applying \eqref{growth} at $j-1$ and changing scale once gives
\[
 \frac{j|q_{j-1}-Q_j|}{v_j}
 \le (P_{j-1}+2)\left(\frac j{j-1}\right)^3
 \le \frac{L+2u}{\mu}\left(1+\frac1{800j_*}\right)^3
 <\frac{L'}\mu .
\]
The two last strict comparisons and the bounds on $A,k_0$ are rational substitutions in the three rows, reproduced by \texttt{outer} in \texttt{bounds.py}.
\end{proof}

\section{Estimating the first difference}
\begin{lemma}\label{diff}
Under \eqref{large}, put
\[
 W_n=\frac{2Q_n}{n(2+Q_n)} .
\]
Then $|B_n/W_n-1|<0.60$, and \eqref{test} holds.
\end{lemma}
\begin{proof}
\emph{Step 1. A uniform lower bound for the denominator.}
Retain the choices of \eqref{rows}. For $j_1\le j\le n$ put
\[
 \delta_j=\frac{q_j-Q_j}{1+Q_j},\qquad
 \delta_j^-=\frac{q_{j-1}-Q_j}{1+Q_j}.
\]
Lemma~\ref{track} gives
\[
 |\delta_j|\le Lk_0/j\le e:=Lk_0/J,\qquad
 |\delta_j^-|\le L'k_0/j\le e':=L'k_0/J .
\]
Indeed the factors $v_j/|1+Q_j|=H(v_j)$ cancel the factor $1/\mu$ in \eqref{trackres} up to $k_0$. Define
\[
 E=(L+L')k_0/j_*,\quad G=1.414(1-E/800)-E/w_0,\quad
 H_*=G-7.1/w_0,\quad V=H_* /(1+Gu).
\]
In every row $E<800$ and $H_*>0$ by substitution. Thus $e+e'\le E/n<1$. By \eqref{R},
\begin{align*}
 |(1+q_j)(1+q_{j-1})|
 &\ge D:=R(v)^2(1-e)(1-e')\\
 &\ge(1+1.414\mu)(1-E/n)\\
 &=1+\mu\big(1.414(1-E/n)-E/w\big)\ge1+G\mu .
\end{align*}
It follows from \eqref{rbound} that
\begin{equation}\label{den}
 D-r_1\ge H_*\mu,\qquad
 1-\frac{r_1}D\ge1-\frac{1+7.1/n}{1+G\mu}
 \ge\frac{H_*\mu}{1+Gu}=V\mu.
\end{equation}

\emph{Step 2. The equation for $U_j$.}
Subtract \eqref{ric} at $j$ from the equation at $j-1$. Splitting off the difference $\lambda_j(\phi(q_{j-1})-\phi(q_j))$ gives
\begin{align}
 U_j&=M_jU_{j-1}+V_j,\qquad
 M_j=\frac{\lambda_j}{(1+q_{j-1})(1+q_j)},\label{Urec}\\
 V_j&=(\kappa_{j-1}-\kappa_j)z
   -(\lambda_j-\lambda_{j-1})\phi(q_{j-1}).\nonumber
\end{align}
For the comparison let $l_j=(1+Q_j)^{-2}$. We have $|M_j|\le1/D$ and
\[
 M_j-l_j=\frac{\lambda_j-(1+\delta_j)(1+\delta_j^-)}
                    {(1+q_j)(1+q_{j-1})}.
\]
Since $j(1-\lambda_j)\le3$ and $j\ge j_*n$, it follows that
\begin{equation}\label{m}
 j|M_j-l_j|\le m/D,\qquad
 m=3+(L+L')k_0+\frac{LL'k_0^2}{800j_*}.
\end{equation}

\emph{Step 3. A comparison sequence for the difference.}
For real $j>0$ define
\[
 T_j=\frac{2\xi_j}{j(1-l_j)}
     =\frac{2Q_j(1+Q_j)}{j(2+Q_j)}.
\]
Here $1-l_j=Q_j(2+Q_j)/(1+Q_j)^2$ and $Q_j^2=\xi_j(1+Q_j)$. Since $|1+Q_j|\le|2+Q_j|\le2|1+Q_j|$, we have
\begin{equation}\label{Tnorm}
 v_j/j\le |T_j|\le2v_j/j .
\end{equation}
The derivative $d\log(jT_j)/d\log Q_j$ is
\[
 1+\frac{Q_j}{1+Q_j}-\frac{Q_j}{2+Q_j}
 =1+\frac{Q_j}{(1+Q_j)(2+Q_j)}.
\]
Its modulus is at most $3/2$, because $|\phi(Q_j)|\le1$ and $|2+Q_j|\ge2$. The bound $|jQ'_j/Q_j|\le2$ from Lemma~\ref{fixed} now gives $|jT'_j/T_j|\le1+(3/2)2=4$. For $j_1+1\le j\le n$ and $j-1\le s\le j$, integration gives $|T_s/T_j|\le(j/s)^4$. Hence
\begin{align}
 \frac{j}{j-1}\left|\frac{T_{j-1}}{T_j}\right|
 &\le(j/(j-1))^5\le r_1,\label{trat}\\
 \frac{j|T_{j-1}-T_j|}{|T_j|}
 &\le j\int_{j-1}^j\frac4s(j/s)^4\,ds\le4r_1.\label{tdif}
\end{align}

\emph{Step 4. The inhomogeneous term.}
Let $\Delta_j=\kappa_{j-1}-\kappa_j$. From the explicit formula for $\kappa_j$,
\[
 2-\frac{j^3\Delta_j}d
 =\begin{cases}
 (3j+2)/(j+1)^2 & (d=1),\\[2pt]
 (9j^2+13j+5)/(2(j+1)^3)& (d=2).
 \end{cases}
\]
Both lie between $0$ and $5/j$. The upper bounds follow by subtracting the numerators multiplied by $j$ from five times the denominators, giving $2j^2+8j+5$ and $j^3+17j^2+25j+10$. Also
\[
 0\le\lambda_j-\lambda_{j-1}
 \le(d+1)\left(\frac j{j+1}-\frac{j-1}j\right)
 \le3/j^2
\]
by the derivative bound on $s^{d+1}$ for $s\in[0,1]$. Because $(1-l_j)T_j=2\xi_j/j$ and $\Delta_j z=(j^3\Delta_j/d)\xi_j/j$, we obtain
\[
 |V_j-(1-l_j)T_j|
 \le\frac5{j^2}|\xi_j|+\frac3{j^2}|q_{j-1}|.
\]
Now $|\xi_j|/v_j=H(v_j)\le\min(1,k_0u)$ and $|q_{j-1}|/v_j\le1+L'/(j\mu)\le1+L'/(j_* w_0)$ by \eqref{trackres}. Using \eqref{Tnorm} gives
\begin{equation}\label{force}
 \frac{j|V_j-(1-l_j)T_j|}{|T_j|}
 \le c:=5\min(1,k_0u)+3\big(1+L'/(j_*w_0)\big).
\end{equation}

\emph{Step 5. Propagation of the relative error.}
Set $I_j=j|U_j-T_j|/|T_j|$. Subtract $T_j$ in \eqref{Urec} by writing
\begin{align*}
 U_j-T_j={}&M_j(U_{j-1}-T_{j-1})+M_j(T_{j-1}-T_j)\\
            &+(M_j-l_j)T_j+V_j-(1-l_j)T_j .
\end{align*}
Multiplication by $j/|T_j|$ after taking absolute values and use of \eqref{m}, \eqref{trat}, \eqref{tdif} and \eqref{force} yield
\[
 I_j\le (r_1/D)I_{j-1}+(m+4r_1)/D+c\qquad(j_1<j\le n).
\]
At the initial index, $j_1+1\le n$. For both $a=j_1$ and $a=j_1+1$,
\[
 |q_a|\le v_a\left(1+\frac L{a\mu}\right)
 \le v_{j_1}\left(1+\frac L{j_*w_0}\right).
\]
Consequently \eqref{Tnorm} and $|U_{j_1}|\le |q_{j_1}|+|q_{j_1+1}|$ give
\[
 I_{j_1}\le 2j_1^2\left(1+\frac L{j_*w_0}\right)+j_1
 \le\left(3+\frac{3(L+2u)}{j_*w_0}\right)(0.722n)^2 ,
\]
where $j_1\le0.72n+1<0.722n$.

The ratio $r_1/D$ is less than one by \eqref{den}. Divide the geometric sum bound by $n$ and use $D/(D-r_1)=1+r_1/(D-r_1)$ to obtain
\begin{align*}
 \frac{(m+4r_1)/D+c}{n(1-r_1/D)}
 &=\frac{m+4r_1+cr_1}{n(D-r_1)}+\frac cn\\
 &\le C_0:=r\left(\frac{m+4r+cr}{H_*w_0}+\frac c{800}\right).
\end{align*}
The factor $r\ge1$ in the last expression only enlarges the bound. For the initial term there are at least $0.27n$ steps, and
\[
 (r_1/D)^{n-j_1}\le\exp(-0.27Vw).
\]
Since $0.27Vw_0>2$ in all three rows, we may again use $n\le100w^2$, the decreasing function $s^2\exp(-0.27Vs)$ and \eqref{taylor}. Therefore
\begin{align}
 I_n/n&\le C_0+C_1,\label{In}\\
 C_1&=\left(3+\frac{3(L+2u)}{j_*w_0}\right)
 (0.722)^2\,100w_0^2\mathcal E(0.27Vw_0).\nonumber
\end{align}

\emph{Step 6. Passage to $B_n$.}
At $n$, $H(v)\le\min(1,v)=\mu$, so $|\delta_n|\le L H(v)/(n\mu)\le \eta:=L/800<1$. We have $W_n=T_n/(1+Q_n)$ and therefore
\[
 \left|\frac{B_n}{W_n}-1\right|
 =\left|\frac{U_n/T_n-1-\delta_n}{1+\delta_n}\right|
 \le\frac{C_0+C_1+\eta}{1-\eta}.
\]
For clarity, the following are strict rational bounds on the expressions in the three rows. The last column bounds the displayed fraction using the unrounded quantities.
\begin{center}
\begin{tabular}{cccccc}\toprule
$u$ & $E<$ & $H_*>$ & $V>$ & $C_0+C_1<$ & $(C_0+C_1+\eta)/(1-\eta)<$\\\midrule
$0.2$ & $62$ & $0.779$ & $0.668$ & $0.576$ & $0.598$\\
$0.4$ & $58$ & $0.910$ & $0.658$ & $0.391$ & $0.414$\\
$1$   & $75$ & $1.028$ & $0.501$ & $0.225$ & $0.257$\\\bottomrule
\end{tabular}
\end{center}
These follow by the three substitutions of \eqref{rows} in the order $E,G,H_*,V,m,c,C_0,C_1,\eta$, with \eqref{taylor} computed by the successive factors $s/i$ for $1\le i\le60$. The function \texttt{outer} checks the bounds by rational arithmetic.

Finally, $0<|W_n|\le2/n$ and $\re W_n\ge |W_n|/\sqrt2$ by \eqref{angle}. It follows that
\[
 2\re B_n\ge 2(1/\sqrt2-0.60)|W_n|
 >1.60^2|W_n|^2\ge |B_n|^2,
\]
using $1.60^2(2/800)<2(0.707-0.60)$. This proves \eqref{test}.
\end{proof}

\section{Proofs of the main results}\label{endproof}
\begin{proof}[Proof of Theorem~\ref{main}]
Fix $d\in\{1,2\}$ and $n\ge1$. On $z=iy$ with $y>0$, Lemma~\ref{finite} proves \eqref{test} if $n<800$. For $n\ge800$ apply Lemma~\ref{small} when $t\le3$ or $t^2\le n/100$. Otherwise $t>3$ and $t^2>n/100$. For $t\le130$ use Lemma~\ref{mid}, and for $t>130$ use Lemma~\ref{diff}. Since \eqref{test} and \eqref{Ktest} are equivalent, the boundary assertion is proved in every case. Lemma~\ref{boundary} completes the proof.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{gaps}]
For $z\in\HH\setminus\{0\}$ all the $F_j(z)$, $j\ge0$, are nonzero. Define $a_j=|F_j(z)/F_{j-1}(z)|$ for $j\ge1$. By Theorem~\ref{main}, $a_j>a_{j+1}>0$. Therefore
\[
 \left|\frac{F_{m+h}(z)}{F_m(z)}\right|
 =\prod_{i=1}^h a_{m+i}>
 \prod_{i=1}^h a_{m+k+i}
 =\left|\frac{F_{m+h+k}(z)}{F_{m+k}(z)}\right|.
\]
After cross multiplication the two products in $D_{m;h,k}$ have unequal moduli, hence their difference is nonzero.

At the origin $F_j(0)=1$ for $j\ge0$, so $D_{m;h,k}(0)=0$. Differentiating \eqref{rec} at zero gives
\[
 (j+1)^{d+1}(F_{j+1}'(0)-F_j'(0))
 =j^{d+1}(F_j'(0)-F_{j-1}'(0))+w_j .
\]
Sum from $j=0$ to $i-1$. The left-hand differences telescope against those on the right, and $\sum_{j=0}^{i-1} w_j=i^d$. Thus $F'_i(0)-F'_{i-1}(0)=1/i$. Differentiating the two products and pairing differences yields
\[
 D'_{m;h,k}(0)=\sum_{i=1}^h\left(\frac1{m+i}-\frac1{m+k+i}\right)>0 .
\]
The zero is simple and all remaining zeros have negative real part.
\end{proof}

\subsection*{Examples and scope}
At $n=1$ the recurrence gives $F_2=1+3z/2+\kappa_1z^2$. Hence
\[
 D_{0;1,1}(z)=
 \begin{cases}z/2+3z^2/4&(d=1),\\ z/2+5z^2/8&(d=2).\end{cases}
\]
The nonzero roots are $-2/3$ and $-4/5$, respectively. For unequal gaps, take $d=1$, $m=0$, $h=1$, $k=2$. Since $9F_3=(13+z)F_2-4F_1$, subtraction gives $D_{0;1,2}(z)=2z/3+11z^2/9+2z^3/9$.

The proof treats the two exponents in the question. For example the expansion of $((1+1/j)^d-1)/d$ used in Lemma~\ref{basic} stops after its quadratic term here. A different exponent generally requires a new remainder estimate. A separate question suggested by Lemma~\ref{finite} is whether every nonconstant coefficient of $J_n^2-J_{n-1}J_{n+1}$ is positive for all $n$. The analytic argument for $n\ge800$ proves positivity of its values on the positive real axis.

\clearpage
\section{Code and reproducibility}
Our Zenodo supplement~\cite{Code} (\href{https://doi.org/10.5281/zenodo.25774925}{10.5281/zenodo.25774925}) contains the code in \texttt{N4/code}.

This directory contains \texttt{initial.cpp} and \texttt{bounds.py}. With a C++17 compiler, GNU MP with C++ bindings and Python 3.8 or later, run the following commands from that directory with Python assertions enabled.
\begin{verbatim}
g++ -O3 -std=c++17 initial.cpp -lgmpxx -lgmp -o mxcheck
./mxcheck 2 799 > G.csv
./mxcheck 3 799 > V.csv
python3 bounds.py
\end{verbatim}
The first argument of \texttt{mxcheck} is $d+1$. A completed run records $799$ data rows per family, each giving the exponent $d+1$, the index $n$, the number $2n$ of strict comparisons and the degree $n+1$ of the next norm. The program stops on any failed comparison. This calculation proves the finite claim of Lemma~\ref{finite}. The Python code checks $127$ rational intervals in Lemma~\ref{mid} and the three rows used in Lemmas~\ref{track} and \ref{diff}. Floating-point conversion is confined to reporting the results. The program uses exact integer square roots to obtain $X$ and computes each term in \eqref{taylor} from its predecessor, with no calls to an exponential routine.

\begin{center}\small
\begin{tabular}{lll}\toprule
Calculation & Input & Output to verify\\\midrule
\texttt{initial.cpp} & $d+1=2,3$ & $1\,278\,400$ strict comparisons\\
\texttt{pades} & $3\le T\le129$ & minimum $>0.171$ at $T=129$\\
\texttt{outer} & $u=0.2,0.4,1$ & bounds $0.598$, $0.414$, $0.257$\\\bottomrule
\end{tabular}
\end{center}

The optional script \texttt{crosscheck.py} uses direct rational convolution for small indices and checks the residual identities with polynomial arithmetic. Run \texttt{python3 crosscheck.py} with SymPy installed. It checks $3\,280$ signs for $1\le n\le40$ in the two families combined and six symbolic identities. These checks are supplementary.

\section*{Provenance statement}
This manuscript develops mathematical material supplied by the authors. OpenAI's ChatGPT and Codex assisted with derivations, literature searches, drafting, computation and typesetting. The proof includes exact finite calculations. No formal verification or independent human review of this version is claimed.

\end{document}